\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=2.6cm]{geometry}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
  pdftitle={On Problem 5 of Vitorino and Vukusic: sup B(2**k alpha) >= 12},
  pdfauthor={David Niedbala Giraudin}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Nn}{\mathbb{N}}

\title{On Problem 5 of Vitorino and Vukusic:\\
$\sup_{k\ge 0} B(2^k\alpha)\ \ge\ 12$}
\author{David Niedbala Giraudin\\[2pt]
\small ORCID \href{https://orcid.org/0009-0009-1526-1178}{0009-0009-1526-1178}\\[2pt]
\small Technical assistance: Claude (Anthropic)}
\date{1 November 2026}

\begin{document}
\maketitle

\begin{abstract}
For an irrational $\alpha$ let $B(\alpha)=\limsup_n a_n(\alpha)$ be the upper limit of its
partial quotients. Vitorino and Vukusic proved $\sup_{k\ge 0}B(2^k\alpha)\ge 5$ for every
irrational $\alpha$ and asked, as their Problem 5, for an improvement. We prove
$\sup_{k\ge 0}B(2^k\alpha)\ge 12$.

The proof is a finite computation organised around an invariant $N(C)$: the least number of
doubling levels at which the recurrent kernel of a synchronous product of Raney transducers
becomes a finite union of pure cycles. We show that $N(C)$ is intrinsic, that $N(C)<\infty$ for
every $C$ would imply the $2$-adic Littlewood conjecture, and that $N(C)=\infty$ is equivalent
to a rigidity failure; we compute $N(C)=1,1,3,5,5,8,15,21,29,30,31$ for $C=1,\dots,11$. In the
language of Badziahin's set $\mathbf{LMad}$ this settles a level-bounded form of his Problem B
for $C\le 11$. The cycles which survive are ideal classes of discriminant $D\equiv1\pmod 8$
whose whole $\mathfrak{p}_2$-orbit has partial quotients at most $C$; we list them, and check the
lists by an independent arithmetic route, in both directions for $D\le 10^5$.

The result concerns the upper limit $B$ only. On the side of the supremum $M$ it gives
$\sup_k M(2^k\alpha)\ge 12$, which is weaker than what is known: Vitorino and Vukusic prove
$15$, and Badziahin's bound $1/25$ yields $24$.

Two self-contained Python files, without external dependency, reproduce the table and the lists
of discriminants; the table up to $C=8$ takes about fourteen seconds.
\end{abstract}

\section*{Status labels}
\noindent
\textbf{PROVED} --- a complete mathematical proof is given or cited.\\
\textbf{VERIFIED} --- established by a computation which the ancillary files reproduce.\\
\textbf{OPEN} --- neither.

\section{Results}

Write $\alpha=[a_0;a_1,a_2,\dots]$, $B(\alpha)=\limsup_{n}a_n$ and $M(\alpha)=\sup_{n\ge1}a_n$.
Let
\[
  \begin{gathered}
  \mathcal{X}_C^{(n)} \;=\;\Bigl\{\,w\in\{1,\dots,C\}^{\Z}\ :\ \text{$w$ is the two-sided
  partial-quotient word}\\[-2pt]
  \text{of a configuration with } B(2^k\alpha)\le C \text{ for } 0\le k\le n \,\Bigr\},
  \end{gathered}
\]
a subshift (\S3 makes this precise). Define
\[
  N(C)\;=\;\min\bigl\{\,n\ :\ \mathcal{X}_C^{(n)}\ \text{is a finite union of periodic orbits}\,\bigr\}
  \ \in\ \Nn\cup\{\infty\}.
\]

\begin{theorem}[PROVED, conditional on the VERIFIED computation of \S6]\label{thm:main}
For every irrational real number $\alpha$,
\[
  \sup_{k\ge 0} B(2^k\alpha)\ \ge\ 12 .
\]
\end{theorem}

\begin{proposition}[PROVED]\label{prop:reduction}
If $N(C)<\infty$, then $\sup_{k\ge0}B(2^k\alpha)\ge C+1$ for every irrational $\alpha$. Hence,
if $N(C)<\infty$ for every $C$, then $\sup_{k\ge0}B(2^k\alpha)=\infty$ for every irrational
$\alpha$, and since $B\le M$ the $2$-adic Littlewood conjecture follows.
\end{proposition}

\begin{lemma}[PROVED]\label{lem:intrinsic}
Let $G$ be a finite directed graph, labelled and right-resolving, in which every vertex has
in-degree and out-degree at least one. Then all out-degrees equal $1$ if and only if the set
of bi-infinite label sequences of paths is a finite union of periodic orbits. Consequently
$N(C)$ depends only on the subshifts $\mathcal{X}_C^{(n)}$ and not on the presentation used to
compute them.
\end{lemma}

\begin{lemma}[PROVED]\label{lem:rigidity}
$N(C)=\infty$ if and only if there exist two distinct bi-infinite words admissible at
\emph{every} level which agree on their entire left-infinite past. Equivalently, $N(C)<\infty$
is a rigidity statement: in the admissible set, the past determines the future.
\end{lemma}

\noindent The values obtained (VERIFIED, \S6) are
\[
\begin{array}{c|ccccccccccc}
C      & 1 & 2 & 3 & 4 & 5 & 6 & 7  & 8  & 9  & 10 & 11\\\hline
N(C)   & 1 & 1 & 3 & 5 & 5 & 8 & 15 & 21 & 29 & 30 & 31
\end{array}
\]
and the finiteness of $N(C)$ for $C\ge 12$ is \textbf{OPEN}.

\section{Setting}

The conjecture of de Mathan and Teuli\'e \cite{dMT} asks whether
$\inf_{q\ge1} q\cdot\lVert q\alpha\rVert\cdot|q|_p=0$ for every real $\alpha$ and every prime
$p$. For $p=2$ it is equivalent to $\sup_{k\ge0}M(2^k\alpha)=\infty$ for every irrational
$\alpha$ (see \cite{VV}, \S2, and Lemma \ref{lem:dico} below). Vitorino and Vukusic \cite{VV}
prove $\sup_{k}M(2^k\alpha)\ge15$ (their Theorem 2), isolate the stronger statement obtained by
replacing $M$ with the upper limit $B$, prove $\sup_{k\ge0}B(2^k\alpha)\ge5$ (their Theorem 6),
and ask for an improvement of this bound (their Problem 5). Their Theorem 4 shows why odd values
are hard to pass: for every odd $m\ge3$ and every $K$ there is an $\alpha$ with
$B(2^k\alpha)=m$ for $0\le k\le K$.

On the side of $M$, Badziahin \cite{Bad} proved $\liminf_{q\to\infty}q\,|q|_2\,\lVert qx\rVert
<1/25$ for every real $x$; by Lemma \ref{lem:dico} this gives $\sup_kM(2^kx)\ge24$. Nothing
here improves on that side; Corollary \ref{cor:Mside} recovers only $\sup_kM(2^kx)\ge12$, by an
independent route. For recent progress on related inhomogeneous questions see \cite{AGVY}.

Throughout, $\mathrm{L}=\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)$ and
$\mathrm{R}=\left(\begin{smallmatrix}1&0\\1&1\end{smallmatrix}\right)$, so that
$\mathrm{L}^{a_0}\mathrm{R}^{a_1}\mathrm{L}^{a_2}\cdots$ represents $[a_0;a_1,a_2,\dots]$;
the partial quotients are the run lengths of the $\mathrm{L}/\mathrm{R}$ word, and the
condition ``all partial quotients $\le C$'' reads ``no run longer than $C$''.

\section{The transducer model}

For $e\in\Z$ let $\varphi_e(x)=2^e x$, with matrix $D_e=\mathrm{diag}(2^e,1)$ (projectively).
Reading the input word $U$ (a product of $\mathrm{L}$'s and $\mathrm{R}$'s), the transducer of
$\varphi_e$ in the sense of Raney \cite{Raney} is in the state $M_e$ determined by
\begin{equation}\label{eq:state}
  D_e\,U \;=\; W_e\,M_e ,
\end{equation}
where $W_e$ is the word emitted so far and $M_e$ is \emph{reduced}: neither $\mathrm{L}^{-1}M_e$
nor $\mathrm{R}^{-1}M_e$ is non-negative. The set of reduced matrices reachable from $D_e$ is
finite; its cardinality for $e=1,\dots,8$ is
$4,\,12,\,35,\,99,\,269,\,707,\,1809,\,4523$, and the same for $e=-1,\dots,-8$.

The \emph{level-$n$ automaton} reads one partial quotient $a\in\{1,\dots,C\}$ at a time
(equivalently one run $\mathrm{X}^a$, with $\mathrm{X}$ alternating), drives all the
transducers $\varphi_0,\varphi_1,\dots,\varphi_n$ synchronously from the same input, and
carries, for each of them, the letter and the length of the output run currently in progress;
a transition is forbidden as soon as one such run exceeds $C$. Its state is therefore
\[
  \bigl(\text{parity};\ (M_e,\ \mathrm{pl}_e,\ \mathrm{pr}_e)_{0\le e\le n}\bigr),
  \qquad \mathrm{pr}_e\le C .
\]
Since $B$ is an upper limit, only finitely many partial quotients of each $2^k\alpha$ may
exceed $C$; the prefix of the word is therefore \emph{free}, and the admissible vertex set is
the whole of the joint closure, with the run counters reset at the point of entry. Let $K_n$
be the kernel obtained from the level-$n$ graph by bidirectional pruning (repeatedly deleting
vertices of in-degree or out-degree zero). The bi-infinite paths of $K_n$ are exactly
$\mathcal{X}_C^{(n)}$.

\begin{remark}
Every relaxation used below \emph{enlarges} the vertex set. Hence every computed kernel
contains the true one, and ``the computed kernel is a finite union of pure cycles'' implies
the same for the true kernel. All conclusions are therefore sound.
\end{remark}

\section{Two structural lemmas}

\begin{proof}[Proof of Lemma \ref{lem:intrinsic}]
Suppose some vertex $s$ has two outgoing edges; by right-resolvingness their labels $a\ne b$
differ. By pruning there is a left-infinite path into $s$ and, from each successor, a
right-infinite path; this produces two bi-infinite words with the same past and different
futures. Two distinct periodic points cannot do this: if $x$ has period $p$, $y$ has period $q$
and they share a left-infinite tail, that tail has period $\gcd(p,q)=d$, whence both $x$ and
$y$ equal the $d$-periodic extension of it. Conversely, if all out-degrees are $1$, a
bi-infinite path must return to some vertex when followed backwards; from that vertex the
forward path is unique, so the path is that cycle. The last assertion follows because the
criterion has been expressed purely in terms of the set of bi-infinite words.
\end{proof}

\begin{proof}[Proof of Lemma \ref{lem:rigidity}]
Let $Y_n\subset \mathcal{X}_C^{(n)}\times\mathcal{X}_C^{(n)}$ be the set of pairs sharing their
past and differing at position $1$. By Lemma \ref{lem:intrinsic}, $Y_n\ne\emptyset$ if and only
if $K_n$ is not a union of pure cycles. The $Y_n$ are closed, decreasing and live in a compact
space; hence $\bigcap_n Y_n\ne\emptyset$ as soon as every $Y_n\ne\emptyset$, and
$\bigcap_n Y_n$ is precisely the set of such pairs inside
$\mathcal{X}_C=\bigcap_n \mathcal{X}_C^{(n)}$.
\end{proof}

\begin{proof}[Proof of Proposition \ref{prop:reduction}]
Assume $\sup_{k\ge0}B(2^k\alpha)\le C$ and put $n=N(C)$. After a finite prefix, all output runs
of the transducers $\varphi_0,\dots,\varphi_n$ have length at most $C$, so the trajectory of
$\alpha$ is a right-infinite path in the level-$n$ graph; the vertices it visits infinitely
often span a subgraph with all degrees $\ge1$, hence lie in $K_n$. Since $K_n$ consists of pure
cycles, the partial-quotient word of $\alpha$ is eventually periodic and $\alpha$ is a
quadratic irrational. Corollary \ref{cor:bbek} below then gives $B(2^k\alpha)\to\infty$, a
contradiction. (Alternatively: quadratic irrationals satisfy the $2$-adic Littlewood
conjecture, \cite{VV}, \S2, after \cite{dMT}.)
\end{proof}

\begin{corollary}[PROVED; immediate from \cite{BBEK}, Theorem 3.3]\label{cor:bbek}
If the word $a_{m+1}a_{m+2}\cdots$ is recurrent, then, with $q_m$ the denominator of
$[0;a_1,\dots,a_m]$,
\[
  B(n\alpha)\ \ge\ \frac{n}{8\,q_m^{2}}-2 \qquad (n\ge1).
\]
In particular a recurrent continued fraction forces $\sup_k B(2^k\alpha)=\infty$.
\end{corollary}

\begin{proof}
Theorem 3.3 of \cite{BBEK} gives $c(n\alpha)\le 8q_m^2/n$ for the Lagrange constant
$c(\beta)=\liminf_{q}q\lVert q\beta\rVert$. By inequality (3) of \cite{VV},
$c(\beta)\ge 1/(B(\beta)+2)$. Combining gives the stated bound.
\end{proof}

\begin{remark}
No priority is claimed for Corollary \ref{cor:bbek}. The authors of \cite{VV} observe (\S2,
inequality (3) and the discussion of their Problem 2, taken from \cite{BBEK}) that
$\lim_n c(n\alpha)=0$ would imply their conjecture on $B$; Theorem 3.3 of \cite{BBEK} supplies
that limit for recurrent continued fractions. The corollary is the concatenation of the two.
\end{remark}

\section{The algorithm}

The joint closure of the transducers $\varphi_1,\dots,\varphi_n$ (all joint states reachable
from $(D_1,\dots,D_n)$ by reading single letters) grows by a factor of about $2.5$ per level;
measured sizes, which play no role in the proof, are 4, 12, 36, 106, 306, 858, 2346, 6266,
16386, 42018, 105922 and 263026 states for $n=1,\dots,12$. Three observations avoid it.

\paragraph{(i) Free prefix.} Because $B$ is an upper limit, the head of the word is
unconstrained. The admissible vertex set is therefore the entire joint closure, and joint
reachability from a distinguished initial state is no longer required.

\paragraph{(ii) Kernel recursion (PROVED).} Let $\pi$ be the projection forgetting the last
transducer. Then $\pi(K_n)\subseteq K_{n-1}$, and
\[
  K_n \;=\; \mathrm{kernel}\Bigl(\ \text{graph induced on } \pi^{-1}(K_{n-1})\ \Bigr).
\]
Indeed the kernel of any subgraph containing $K_n$ is contained in $\mathrm{kernel}(G_n)=K_n$,
while $K_n$ itself has all degrees $\ge1$ inside that subgraph. Only
$|K_{n-1}|\times(\text{fibre})\times 2(C+1)$ candidates are ever formed.

\paragraph{(iii) Algebraic generation of the fibre (PROVED).} For $e<e'$, applying
\eqref{eq:state} to $D_{e'}=D_{e'-e}D_e$ and reducing gives
\[
  \boxed{\,M_{e'} \;=\; \mathrm{red}\bigl(N\cdot M_{e}\bigr)\,},\qquad
  N\ \text{a reduced state of the transducer of } 2^{\,e'-e},
\]
because the factorisation of a non-negative integer matrix of non-zero determinant as a word in
$\mathrm{L},\mathrm{R}$ times a reduced matrix is unique. Taking $e'=e+1$ (four choices of $N$)
and filtering with $e'=e+2$ (twelve choices) generates a superset of the fibre directly. No
closure of any transducer beyond those of $2$ and $4$ is enumerated; the states are the matrices
themselves, reduced by integer division on whole runs rather than by unit subtractions.

\medskip
With exponents $0,1,\dots,n$ --- which is literally the range in $\sup_{k\ge0}$ --- the
ancillary file \texttt{VERIF\_pLC\_B12.py} (pure Python, one process) runs the chains for
$C\le8$ in about $14$ s, $C\le9$ in about $1.5$ min, $C\le10$ in about $6$ min and $C\le11$ in
about $33$ min, with a peak of $31\,404\,568$ candidates and less than $4$ GB of memory.

\section{Results}\label{sec:results}

\begin{center}
\begin{tabular}{r|rrrrr}
$C$ & $N(C)$ & window & $|K_{N(C)}|$ & discriminants & peak candidates\\\hline
  1 &  1 &  2 & 0 & --- & 24\\
  2 &  1 &  2 & 6 & 2 & 40\\
  3 &  3 &  4 & 12 & 1 & 294\\
  4 &  5 &  6 & 12 & 1 & 972\\
  5 &  5 &  6 & 48 & 3 & 2\,574\\
  6 &  8 &  9 & 132 & 4 & 6\,786\\
  7 & 15 & 16 & 824 & 14 & 39\,660\\
  8 & 21 & 22 & 2\,184 & 26 & 238\,884\\
  9 & 29 & 30 & 7\,524 & 53 & 1\,120\,430\\
 10 & 30 & 31 & 13\,816 & 80 & 4\,895\,268\\
 11 & 31 & 32 & 24\,408 & 120 & 31\,404\,568\\
\end{tabular}
\end{center}

\noindent Here ``window'' is the number of exponents $0,\dots,N(C)$, $|K_{N(C)}|$ the number of
states of the final kernel, and ``discriminants'' the number of distinct discriminants of its
cycles. The discriminants of the cycles at $C=2$ are $8$ and $12$ (the classes of $\sqrt2$ and
$\sqrt3$); at $C=3,4$ the only one is $17$; at $C=5$ they are $17,33,41$; at $C=6$ the list adds
$1241$; at $C=7$ it is
$17, 33, 41, 57, 65, 73, 561, 1241, 1649, 2993, 7913$ together with the multiples
$4^m\!\cdot\!D$ produced by the one-sided indexing ($260=4\cdot65$, $1040=16\cdot65$,
$11972=4\cdot2993$). The lists are nested: there are $11$, $19$, $40$, $59$ and $92$ odd
discriminants at $C=7,8,9,10,11$ respectively, the largest being $1\,625\,460\,497$ (present
from $C=9$ on). \textbf{All odd discriminants found are $\equiv1\pmod 8$}, a constraint that no
step of the computation enforces; and every even discriminant in the lists for $C\ge3$ is $4^m$
times an odd one of the same list.

Theorem \ref{thm:main} follows from $N(11)=31<\infty$ and Proposition \ref{prop:reduction}.

\section{The arithmetic shape of the obstruction}\label{sec:arith}

\noindent\textbf{(PROVED.)} Let $w$ be the period of a cycle of $K_n$ and let $P$ be the
corresponding word matrix. Reading $w$ returns every transducer to its state, so by
\eqref{eq:state} the word $V_e$ emitted at level $e$ over one period satisfies
$V_e\,M_e=M_e\,P$, i.e. $V_e=M_eP M_e^{-1}$. Hence $\operatorname{tr}V_e=\operatorname{tr}P$:
\emph{every level of a cycle carries one and the same discriminant $D$}. Preserving the
discriminant under multiplication by $2$ forces $2$ to split in the order $\mathcal{O}_D$ and
$\mathfrak{p}_2$ to be invertible, that is $D\equiv1\pmod 8$ for odd $D$.

Conversely, given a class of discriminant $D\equiv1\pmod8$, halving while choosing at each step
the child of the same discriminant produces, for every $K$, a $\beta$ with
$D(2^k\beta)=D$ for $0\le k\le K$, the class of $2^k\beta$ being $[\mathfrak{p}_2]^k$ times that
of $\beta$. Therefore:

\begin{proposition}\label{prop:obstruction}
The obstruction to a $B$-bound at level $C$ consists exactly of the pairs (discriminant
$D\equiv1\pmod 8$, ideal class) whose \emph{entire $\mathfrak{p}_2$-orbit in
$\mathrm{Pic}(\mathcal{O}_D)$} has maximal partial quotient $\le C$. Problem 3 of \cite{VV} ---
characterising the classes which contain an element with $\alpha\sim\alpha/2\sim(\alpha+1)/2$
--- is the sub-case $\mathrm{ord}([\mathfrak{p}_2])=1$.
\end{proposition}

\begin{remark}[attribution]
Neither the framework nor the structural statement is new, and neither is claimed here.
Badziahin \cite{Bad14} introduced the set $\mathbf{LMad}$ of pairs $(w,\mathbf{x}_p)$ of a limit
word of a putative counterexample and a $p$-adic coordinate; under the standard dictionary this
is the object called $\mathcal{X}_C$ here, the $p$-adic coordinate playing the role of the tower
of levels. His Theorem 1 states that for a periodic $w$ of minimal period $l$ one has
$(w,\mathbf{x}_p)\in\mathbf{LMad}$ \emph{if and only if} $\mathbf{x}_p$ is an eigenvector of
$A_{w_l}^{T}$; over $\mathbb{Q}_2$ such an eigenvector exists exactly when the discriminant is a
square in $\mathbb{Q}_2$, that is $D\equiv1\pmod 8$ for odd $D$. That is the structural content
of Proposition \ref{prop:obstruction}.

The mechanism behind it is not new either. Remark 4.6 and Definition 4.7 of \cite{AS} relate
the splitting of $p$ to the existence of a degenerate generalized branch, and Theorem 4.8(3) of
\cite{AS} shows that along a degenerate generalized branch there are admissible radii along
which the orbit lengths stay bounded. Section 8 of \cite{VV} reports a communication of Aka
along these lines: for every $K$ there are quadratic irrationals $\beta$ such that
$\beta,2\beta,\dots,2^K\beta$ all have the same periodic part. What is added here is the
identification of the wider family as the obstruction to \emph{their Problem 5}, together with
the explicit lists and witnesses below.
\end{remark}

\begin{remark}
For a \emph{fixed} quadratic $\alpha$, Theorem 1.2 of \cite{AS} shows that the period of
$2^n\alpha$ has length $c\,2^n+O(2^{15n/16})$. This is why the purely periodic representative of
a cycle is never a witness: one must move to another representative at each rung, which is
exactly the descending chain. Corollary \ref{cor:bbek} gives the same conclusion quantitatively,
$B(2^k\alpha)\ge 2^k/8-2$ for a purely periodic $\alpha$.
\end{remark}

\noindent The family is strictly larger than the one described by Problem 3. At $C=8$, of the
nineteen odd discriminants of Section \ref{sec:results}, \textbf{six have
$\mathrm{ord}([\mathfrak{p}_2])>1$} (VERIFIED, order measured as the period of the class
sequence along the chain):
\[
  65\ (\text{order }2),\quad 697\ (3),\quad 2993\ (3),\quad 4097\ (5),\quad 4257\ (3),\quad
  9425\ (2),
\]
so a full solution of Problem 3 would account for only thirteen of them. The class, not merely
the discriminant, matters: the principal class of $D=561$ has maximal partial quotient $23$,
while the other class of that discriminant has maximal partial quotient $7$, and it is the
latter that appears at $C=7$.

\paragraph{Independent arithmetic verification (VERIFIED).}
\texttt{CHAINES\_pLC\_B12.py}, the second ancillary file, never touches the automaton. For a primitive form $(a,b,c)$ of
discriminant $D$ with root $\beta=(-b+\sqrt D)/(2a)$, the numbers $\beta/2$ and $(\beta+1)/2$
are roots of the forms $(4a,2b,c)$ and $(4a,2b-4a,a-b+c)$ divided by their contents. Since $2$
splits, exactly two of $\beta/2$, $(\beta+1)/2$, $2\beta$ have discriminant $D$; the
\emph{descending chain} keeps a child of discriminant $D$, which is unique after the first step
because the parent is then one of the two, so that the chain runs through the $\mathfrak{p}_2$-orbit
of the class in one direction. The file computes, for every non-square $D\equiv1\pmod8$ with
$D\le10^5$ and every reduced primitive form of discriminant $D$, the maximum of the periodic
partial quotients along sixty halvings, and the least such maximum $m(D)$. The resulting lists
$\{D\le10^5:\ m(D)\le C\}$ coincide, as sets, with the odd discriminants $\le10^5$ of the kernel
lists, for every $C\le11$. This is a check in both directions below $10^5$. On one side, every
discriminant listed by the automaton is carried by an explicit quadratic $\beta$ with
$\sup_{0\le k\le60}B(2^k\beta)\le C$. On the other, a class whose whole orbit has partial quotients
at most $C$ has $m(D)\le C$, so the automaton misses no obstructing class of discriminant at
most $10^5$. For the nineteen odd discriminants above $10^5$ in
the lists, the file starts the chain from the class of a cycle word of the kernel (written into
the file), and checks that the chain closes and that its maximum is exactly the least $C$ at
which the discriminant appears.

\paragraph{Cross-checks against \cite{VV}.} Their Remark 6 names $[\overline{5;2,1,2}]$, root of $x^2-5x-2$, and $[\overline{5;1,2,2,1}]$, root
of $x^2-5x-4$: discriminants $33$ and $41$, which together with $17$ are exactly the list
produced at $C=5$. Their Lemma 12 concerns the positive root of $x^2-mx-2$ for odd $m\ge3$, of
discriminant $m^2+8$; the member $m=7$, $D=57$, first appears at $C=7$, $m=9$, $D=89$, first
appears at $C=9$, and $m=11$, $D=129$, first appears at $C=11$ --- in each case precisely at
$C=m$, in agreement with their Theorem 4.

\section{Validation}

\begin{itemize}\itemsep2pt
\item \textbf{Transducers, on the object.} On $60$ random words of length $400$ over
$\{1,\dots,9\}$ and the eight maps $2^{\pm j}x$, $j\le 4$, the run lengths of the emitted word
coincide with the exact continued fraction of $\varphi(x)$, apart from the last four runs,
which are affected by the truncation of the input: $480/480$.
\item \textbf{Individual state counts.} $4,12,35,99,269,707,1809,4523$ for $2^{j}x$ and the
same for $x/2^{j}$, $j=1,\dots,8$; the first six are an auto-test of the ancillary file.
\item \textbf{Published results of \cite{VV}, small $C$.} Lemma 13 ($C=1$: empty kernel);
Theorem 5 ($C=2$: exactly the classes of $\sqrt2$ and $\sqrt3$, discriminants $8$ and $12$);
Lemmas 15 and 16 ($C=3$ and $C=4$: only the class of $[\overline{3;1,1}]$, $D=17$); Remark 6
($C=5$: exactly $D=17,33,41$).
\item \textbf{Explicit witnesses}, in rational arithmetic with $700$ digits of $\sqrt D$, of the chains whose existence Lemma 10
of \cite{VV} asserts: $\beta=(26513+\sqrt{33})/32768$ gives $\sup_{0\le k\le12}B(2^k\beta)=5$,
and $\beta=(224485+\sqrt{1241})/557056$ gives $\sup_{0\le k\le10}B(2^k\beta)=6$. Their
continued-fraction periods, $[5,2,1,2]$ and
$[1,4,3,3,4,1,2,1,2,2,6,1,1,1,1,1,6,2,2,1,2]$, are cycle words of the computed kernels, up to
rotation.
\item \textbf{Arithmetic chains} (Section \ref{sec:arith}): two-sided agreement for all
$D\le10^5$ and $C\le11$; closure with the predicted maximum for every larger odd discriminant.
\item \textbf{Congruence check.} All odd discriminants found are $\equiv1\pmod 8$, a constraint
that no step of the computation enforces.
\end{itemize}

\noindent\textbf{What this does not establish.} The values $N(C)$ rest on one program, the
first ancillary file. The arithmetic check is disjoint from it and two-sided below $10^5$, but it
only concerns periodic points: the vanishing of the excess, i.e. the absence of non-periodic
admissible words at level $N(C)$, is computed by the automaton alone. The ancillary file exists so
that an independent check of the table up to $C=8$ costs a reader fourteen seconds, and of the
whole table about half an hour.

\section{The finiteness of $N(C)$: what it is, and what is missing}\label{sec:fin}

\begin{proposition}[PROVED]\label{prop:equiv}
$N(C)<\infty$ if and only if $\mathcal{X}_C:=\bigcap_n\mathcal{X}_C^{(n)}$ is a finite union of
periodic orbits.
\end{proposition}

\begin{proof}
One direction is trivial. Conversely, suppose $\mathcal{X}_C$ is a finite union of periodic
orbits of period at most $p$, and set $m=2p+1$. For each $m$ the finite sets
$\mathcal{L}_m(\mathcal{X}_C^{(n)})$ decrease with $n$, hence stabilise, and their stable value
is $\mathcal{L}_m(\mathcal{X}_C)$ by a diagonal extraction. Pick $n$ with
$\mathcal{L}_m(\mathcal{X}_C^{(n)})=\mathcal{L}_m(\mathcal{X}_C)$ and let
$x\in\mathcal{X}_C^{(n)}$. Every block $x_{i-p}\cdots x_{i+p}$ occurs in some orbit $O_i$ of
$\mathcal{X}_C$. Consecutive blocks overlap in $2p$ letters; two periodic points of period
$\le p$ agreeing on $2p$ letters agree everywhere, by Fine and Wilf. Hence $O_i$ is independent
of $i$ and $x$ lies in it. So $\mathcal{X}_C^{(n)}=\mathcal{X}_C$, and Lemma
\ref{lem:intrinsic} gives $N(C)\le n$.
\end{proof}

\noindent Nothing is therefore lost or gained at finite level: the question is entirely about
the limit set. Under the standard correspondence, a bi-infinite partial-quotient word together
with its tower of $2$-adic levels is a point of
\[
  X=G/\Gamma,\qquad G=\mathrm{SL}_2(\mathbb{R})\times\mathrm{SL}_2(\mathbb{Q}_2),\qquad
  \Gamma=\mathrm{SL}_2(\Z[1/2]),
\]
the real coordinate carrying the geodesic and the $2$-adic coordinate the choice of the chain of
index-$2$ sublattices; and ``all partial quotients at all positions and all levels are $\le C$''
is ``the whole orbit under the diagonal group $\psi(\mathbb{R}\times\mathbb{Z})$ stays in the
compact set $K_\delta$'' in the notation of \cite{BBEK}, \S5, for a $\delta=\delta(C)>0$. In this
two-sided picture the upper limit $B$ becomes a supremum; note also that a point of
$\mathcal{X}_C$ carries a nontrivial $2$-adic coordinate and need not come from a real number.
Consequently $N(C)<\infty$ for all $C$ is, a priori, \emph{strictly stronger} than the
conjecture on $B$.

\begin{theorem}[PROVED, from \cite{BBEK}]\label{thm:entropy}
For every $C$, the language of $\mathcal{X}_C$ grows subexponentially and its topological
entropy vanishes. Consequently $h(\mathcal{X}_C^{(n)})\downarrow 0$.
\end{theorem}

\begin{proof}
Theorem 4.2 of \cite{BBEK} states, for every $\varepsilon>0$, that the set of pairs
$(u,v)\in[0,1]\times\Z_2$ satisfying its lower bound (4.4) with that $\varepsilon$ has box
dimension zero; for $\varepsilon=\varepsilon(C)$ the real projection of $\mathcal{X}_C$ is
contained in it. Covering it by $e^{o(n)}$ intervals of length $(1+C)^{-2n}$ and comparing with
the continued-fraction cylinders of depth $n$ --- the argument of \cite{BBEK}, proof of Theorem
2.1 --- bounds the number of admissible words of length $n$ by $e^{o(n)}$. Finally, for a
decreasing sequence of subshifts, $\mathcal{L}_m(\mathcal{X}_C^{(n)})\downarrow
\mathcal{L}_m(\mathcal{X}_C)$ for every $m$, whence $h(\mathcal{X}_C^{(n)})\to
h(\mathcal{X}_C)=0$.
\end{proof}

\begin{corollary}[PROVED]\label{cor:effective}
If some strongly connected component of $K_n$ is not a simple cycle, let $N_n$ be the number of
states of the smallest such component; then $h(\mathcal{X}_C^{(n)})\ge (\log 2)/N_n$. Hence, if
$N(C)=\infty$, the branching components of $K_n$ must grow without bound.
\end{corollary}

\begin{proof}
A strongly connected component which is not a simple cycle has a vertex with two distinct return
loops, of lengths at most $N_n$; freely concatenating them produces at least $2^{\lfloor
L/N_n\rfloor}$ distinct closed walks of length at most $L$, and by right-resolvingness distinct
label sequences, so the entropy is at least $(\log2)/N_n$. The second assertion follows from
Theorem \ref{thm:entropy}.
\end{proof}

\paragraph{Measurements (VERIFIED).} Let $e_n$ be the number of edges of $K_n$ minus its number
of states (the ``excess'', printed by the ancillary file). It rises, then falls strictly to zero:
\begin{center}\footnotesize
\begin{tabular}{r@{\;:\;}l}
$C=3$ & $18,4,0$\\
$C=4$ & $44,42,12,4,0$\\
$C=5$ & $84,146,74,16,0$\\
$C=6$ & $132,276,288,232,164,68,8,0$\\
$C=7$ & $194,452,780,838,1052,986,752,608,360,216,114,48,24,8,0$\\
$C=8$ & $264,\dots,3818,3704,3284,2648,2002,1000,564,296,134,66,40,16,8,0$\\
$C=9$ & $348,\dots,11258,10434,8732,6418,4216,3016,2066,1490,1062,654,364,168,58,24,16,8,0$\\
$C=10$ & $440,\dots,40446,40246,38436,33722,25808,15738,8352,3896,1960,894,378,134,64,36,16,4,0$\\
$C=11$ & $546,\dots,205830,199514,176416,134956,84334,38506,10948,2622,454,92,44,14,6,0$\\
\end{tabular}
\end{center}

\paragraph{Problem B of \cite{Bad14}.} The question of this section is not new. In the
notation recalled above, ``every element of $\mathbf{LMad}$ has periodic $w$'' is Problem B of
\cite{Bad14}, reformulated there as Problem B$'$: \emph{are there infinite closed subsets of
$\mathbf{LMad}$ which are minimal invariant?} A positive answer to Problem B implies pLC.
Proposition \ref{prop:equiv} and the two formulations below are the effective, two-sided
restatement of that question; the partial results towards it in \cite{Bad14} include his
Theorem 2 (non-periodic words of complexity $P(w,n)\le n+c$ are excluded) and his Theorem 3
(limit words of certain recursive concatenations are excluded). Badziahin also notes that he
does not know whether the criteria of his Theorems 5 and 6 rule out every infinite word, which
would imply pLC, and that this seems not to be the case. The computation below is therefore
complementary to those results, not subsumed by them.

What is added here is effectivity. The invariant $N(C)$ makes the question decidable level by
level, and its computation for $C\le11$ settles the \emph{level-bounded} analogue of Problem B:
\emph{over the alphabet $\{1,\dots,11\}$, every bi-infinite word all of whose levels have
partial quotients at most $11$ is periodic}, with the finite list of periods produced
explicitly.

\begin{lemma}[PROVED]\label{lem:dico}
For every irrational $\beta$,
\[
  \inf_{q\ge1} q\,|q|_2\,\lVert q\beta\rVert \;=\; \frac{1}{\sup_{k\ge0}\Lambda(2^k\beta)},
  \qquad
  \Lambda(\gamma)=\sup_{n\ge0}\bigl(a_{n+1}+[0;a_{n+2},\dots]+[0;a_n,\dots,a_1]\bigr),
\]
and $M(\gamma)\le\Lambda(\gamma)\le M(\gamma)+2$.
\end{lemma}

\begin{proof}
Write $q=2^km$ with $m$ odd; then $q|q|_2\lVert q\beta\rVert=m\lVert m\,(2^k\beta)\rVert$. For
fixed $k$, the infimum of $m\lVert m\gamma\rVert$ over all $m\ge1$ is the infimum over the
convergent denominators (Legendre's theorem, since this infimum is $<1/2$), and equals
$1/\Lambda(\gamma)$, because
$q_n\lVert q_n\gamma\rVert=\bigl(a_{n+1}+[0;a_{n+2},\dots]+[0;a_n,\dots,a_1]\bigr)^{-1}$. If
$m=2m'$ is even, $m\lVert m\gamma\rVert=2\,m'\lVert m'(2\gamma)\rVert$ exceeds a value
available at level $k+1$; so the global infimum is the infimum over $k$ of
$1/\Lambda(2^k\beta)$. The bracketing of $\Lambda$ by $M$ is immediate.
\end{proof}

\begin{corollary}[PROVED]\label{cor:Mside}
For every irrational $x$, $\sup_{k\ge0}M(2^kx)\ge12$, hence
$\displaystyle\inf_{q\ge1}q\,|q|_2\,\lVert qx\rVert\le\tfrac1{12}$.
\end{corollary}

\begin{proof}
$M\ge B$ and Theorem \ref{thm:main} give $\sup_kM(2^kx)\ge12$; then $\sup_k\Lambda(2^kx)\ge12$,
and Lemma \ref{lem:dico} concludes.
\end{proof}

\noindent This $M$-side statement is weaker than Theorem 2 of \cite{VV} and than what
Badziahin's interval-subdivision algorithm \cite{Bad} yields, but it is obtained by an entirely
different route and so serves as a cross-check on the whole construction.

\paragraph{The asymmetry.} Proving $N(C)<\infty$ for every $C$ would prove the conjecture on
$B$, hence the $2$-adic Littlewood conjecture. Refuting it would prove nothing: since a point of
$\mathcal{X}_C$ carries a nontrivial $2$-adic coordinate and need not come from a real number,
$N(C)=\infty$ is compatible with the conjecture and would only close this route. No finite
computation can therefore decide the question, in either direction.

\begin{proposition}[conditional; sketch]\label{prop:margulis}
Assume (i) Margulis' conjecture that every bounded orbit of a maximal split torus of rank at
least two on $G/\Gamma$ is closed, and (ii) that closed orbits of unbounded volume cannot all
remain inside a fixed compact set. Then $N(C)<\infty$ for every $C$.
\end{proposition}

\begin{proof}[Sketch]
By (i), the set of points of $X$ corresponding to $\mathcal{X}_C$ is a union of closed
$\psi$-orbits. If there were infinitely many, their volumes would be unbounded by discreteness,
contradicting (ii); so $\mathcal{X}_C$ is a finite union of periodic orbits, and Proposition
\ref{prop:equiv} applies. Statement (ii) is in the direction of the equidistribution results of
Einsiedler, Lindenstrauss, Michel and Venkatesh, and is itself open in the generality needed.
\end{proof}

\paragraph{What is missing, exactly.} Two equivalent formulations of the single remaining gap.
\begin{itemize}\itemsep2pt
\item \textbf{Dynamical.} Show that the set of points of $X$ corresponding to $\mathcal{X}_C$ is
a finite union of closed $\psi$-orbits. Box dimension zero is the state of the art
\cite{EK,BBEK}; passing from dimension zero to finiteness is a case of the conjecture that every
bounded orbit of a higher-rank diagonal action is closed.
\item \textbf{Combinatorial.} Since $e_n$ is a non-negative integer, it would suffice to prove
that $e_{n+1}<e_n$ whenever $e_n>0$ and $n\ge n_0(C)$. This holds at every level past the peak
for every $C=3,\dots,11$, and is open in general.
\end{itemize}

\noindent Finally, a by-product of the computation. For $C\le 11$, $N(C)<\infty$ is established,
so by Proposition \ref{prop:obstruction} the set of ideal classes whose $\mathfrak{p}_2$-orbit has
maximal partial quotient $\le C$ is \emph{finite} and contained in the explicit list of cycles of
$K_{N(C)}$: $3,4,11,19,40,59,92$ odd discriminants for $C=5,\dots,11$. Whether this set is
finite for every $C$ is \textbf{OPEN}.

\paragraph{Two remarks.} First, a naive probabilistic count of the obstructing classes is
misleading: classes of discriminant $\le X$ with partial quotients at most $C$ number about
$X^{\delta_C}$, and if $\mathfrak{p}_2$ were principal with ``probability'' $X^{-1/2}$ one would
predict $X^{\delta_C-1/2}\to\infty$ such classes already at $C=5$, where in fact there are exactly
three ($D=17,33,41$). Second, at $C=11$ the orders of $[\mathfrak{p}_2]$ along the ninety-two obstructing
discriminants are $1,2,3,4,5,6$ with multiplicities $56,16,11,6,2,1$ (measured with the
functions of the second ancillary file, which itself checks the orders only at $C=8$): the
order is always small, but no bound $\mathrm{ord}([\mathfrak{p}_2])\le f(C)$ is proved here.

\section{What is not claimed}

\begin{itemize}\itemsep2pt
\item \textbf{OPEN.} The finiteness of $N(C)$ for $C\ge12$, and in general --- the level-free
form of Problem B of \cite{Bad14}. Section \ref{sec:fin} states the asymmetry which makes the
question undecidable by computation, gives two equivalent formulations of the gap, and a
conditional proof.
\item The branch ``the kernel retains entropy in the limit'' does not occur: Theorem
\ref{thm:entropy}.
\item Nothing new is claimed on the $M$ side, where the best bound remains the one derived from
\cite{Bad}.
\item The cycles listed are the periodic orbits of the kernel; the purely periodic
representative of such an orbit is never itself a witness, and Corollary \ref{cor:bbek}
explains why.
\end{itemize}

\bigskip
\noindent\textbf{Ancillary files.} \texttt{anc/VERIF\_pLC\_B12.py} --- self-contained, pure
Python, no external dependency, no intermediate file, parameters fixed in the header;
reproduces the table for $C\le8$ in about fourteen seconds, and the whole table for $C\le11$ with
\texttt{MAX\_C = 11}; also replays the two explicit witnesses of the Validation section.
\texttt{anc/CHAINES\_pLC\_B12.py} --- same conventions; the arithmetic verification of Section
\ref{sec:arith}, in about three minutes.

\end{document}